\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,amsmath,amsthm}
\usepackage[margin=1.15in]{geometry}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Dd}{D^{(2)}}
\begin{document}
\title[Wilson primes in characteristic two, class number one]{Wilson primes for the coordinate rings\\ of class number one in characteristic two}
\author{David Niedbala Giraudin}
\address{Independent researcher, France. ORCID 0009-0009-1526-1178}
\date{24 November 2026}
\begin{abstract}
Besides the polynomial rings, four coordinate rings $A$ of a curve over a finite field minus one
rational point are known to have class number one, and by the classification of function fields of class number one
there is no other. For the one of characteristic $3$, the Wilson primes were
characterised in \cite{G}. We treat the three rings of characteristic $2$:
$y^2+y=x^3+x+1$ over $\F_2$, $y^2+y=x^3+\alpha$ over $\F_4$, and $y^2+y=x^5+x^3+1$ over $\F_2$ (genus $2$). With the Wilson
product $W_d$ of \cite{G}, a prime $\pi$ of degree $d$ is a Wilson prime, i.e.\ $W_d\equiv-1\pmod{\pi^2}$, if and only if
$\pi$ divides $\Dd\pi+(f'+\kappa)D\pi$, where $D=d/dx$, $\Dd$ is the second Hasse derivative and $\kappa\in\F_q$ is
an explicit function of the leading coefficients of $\pi$. In genus $1$ this is equivalent to the identity
$\Dd\pi=t\,D(t\pi)$ with $t=x+a$, $a\in\F_q$ explicit, and there is no Wilson prime of degree $\equiv0,3\pmod 4$; in
genus $2$ it is equivalent to $\Dd\pi+(x^4+x^2+\kappa)D\pi=(x^2+x+1+\kappa)\pi$ for $d\ge 4$, and there is no Wilson
prime of degree $\equiv2,3\pmod4$, $d\ge4$. The criteria are confirmed by exact computation on $15\,302$ primes.
The product $W_d$ and the notion of Wilson prime refer to the given model of the ring.
\end{abstract}
\maketitle

\section{Setting and statements}
The function fields of positive genus over a finite field with class number one are classified: there are eight of
them \cite{LMQ,S,MS}. A field of positive genus and class number one has at most one place of degree one, and exactly
four of the eight have one; they are the four fields found by MacRae \cite{M}, defined by
$y^2=x^3-x-1$ over $\F_3$ and
\begin{align*}
\text{(I)}\quad & y^2+y=x^3+x+1 \ \text{ over } \F_2,\\
\text{(II)}\quad & y^2+y=x^3+\alpha \ \text{ over } \F_4\quad(\alpha^2+\alpha+1=0),\\
\text{(III)}\quad & y^2+y=x^5+x^3+1 \ \text{ over } \F_2 .
\end{align*}
In each case there is a unique place $\infty$ of degree one, and the ring $A$ of functions regular outside $\infty$ is
a principal ideal domain with $A^\times=\F_q^\times$. The first field is treated in \cite{G}. Here we fix one of
(I), (II), (III), write $k=\F_q$, $y^2+y=f(x)$, $\gamma=\deg f\in\{3,5\}$, so that $A=k[x,y]/(y^2+y-f)$, the genus is
$g=(\gamma-1)/2$, and $\deg:=-\ord_\infty$ satisfies $\deg x=2$, $\deg y=\gamma$. Let
$S=\{0,2,4,\dots\}\cup\{\gamma,\gamma+2,\dots\}$; for $j\in S$ put $m_j=x^{j/2}$ ($j$ even), $m_j=x^{(j-\gamma)/2}y$
($j$ odd). The $m_j$ form a $k$-basis of $A$, $\deg m_j=j$, and we write $a=\sum_{j\in S}a_jm_j$, with $a_j=0$ for
$j\notin S$. For a prime $\pi$, $\deg\pi=\dim_kA/\pi$.

\begin{definition}
For $d\in S$, $d\ge2$, $V_d$ is the $k$-span of the $m_j$ with $j\in S$, $j-d\notin S$, and
$W_d=\prod_{v\in V_d\setminus\{0\}}v$. A prime $\pi$ of degree $d$ is a \emph{Wilson prime} if
$W_d\equiv-1\pmod{\pi^2}$.
\end{definition}
In genus $1$, $V_d$ is spanned by the $m_j$, $j\le d+1$, $j\ne d$, as in \cite{G}; in genus $2$ and $d\ge4$ by the
$m_j$ with $j<d$ together with $m_{d+1}$, $m_{d+3}$, and $V_2=k+ky$. The space $V_d$, hence $W_d$ and the notion of
Wilson prime, depend on the chosen coordinates $x,y$. In $\F_q[t]$ the analogous product is Thakur's $F_d$ \cite{T13,T24}; the
generalisation to class number one is asked for in \cite[\S 7.5, Question (2)]{T24}.
\begin{lemma}\label{lem:res}
$\dim_kV_d=d$, and for every prime $\pi$ of degree $d$ the reduction $V_d\to A/\pi$ is bijective. Hence
$W_d\equiv-1\pmod\pi$.
\end{lemma}
\begin{proof}
The degree of a non-zero element of $V_d$ lies in $S\setminus(d+S)$, a set with $d$ elements, and the degree of a
non-zero multiple of $\pi$ lies in $d+S$. So $V_d\cap\pi A=0$ and $\dim V_d=d=\dim A/\pi$.
\end{proof}

\subsection*{Derivatives} $A$ is \'etale over $k[x]$ (the polynomial $Y^2+Y-f$ is separable at every point), so
$\Omega_{A/k}=A\,dx$ and the iterative Hasse--Schmidt derivation $(D^{(n)})_{n\ge0}$ of $k[x]$,
$D^{(n)}x^i=\binom inx^{i-n}$, extends uniquely to the function field \cite{HS}; it maps $A$ into $A$ and remains
iterative, because $Y^2+Y-f(x+\varepsilon)$ has a unique root in $A[[\varepsilon]]$ lifting $y$ (its derivative in $Y$ is $1$). We use $D=D^{(1)}$ and $\Dd$. Explicitly
$Dy=f'$ and $\Dd y=f^{[2]}+f'^2$, where $f^{[2]}=\Dd f$: indeed $(y+\delta)^2+(y+\delta)=f(x+\varepsilon)$ modulo
$\varepsilon^3$ has the solution $\delta=f'\varepsilon+(f^{[2]}+f'^2)\varepsilon^2$. We use the rules
\begin{equation}\label{rules}
\begin{gathered}\Dd(ab)=\Dd a\cdot b+Da\cdot Db+a\cdot \Dd b,\\ D\circ D=0,\qquad D\circ \Dd=\Dd\circ D,\qquad \Dd\circ \Dd=0,\end{gathered}
\end{equation}
which follow from $D^{(i)}\circ D^{(j)}=\binom{i+j}iD^{(i+j)}$ in characteristic $2$. If $\pi$ is prime, its zeros
are simple and $x-x(P)$ is a uniformiser at every affine point $P$, so $D\pi$ is a unit modulo $\pi$.

For a prime $\pi$ of degree $d$, normalised by $\pi_d=1$, put
\[ \kappa(\pi)=\pi_{d-1}\ \text{ in cases (I), (II)},\qquad \kappa(\pi)=\pi_{d-3}+\pi_{d-1}\pi_{d-2}\ \text{ in case (III)}, \]
an element of $\F_q$.
\begin{theorem}\label{thm:A}
Let $\pi$ be a prime of degree $d\ge2$, normalised by $\pi_d=1$. Then $\pi$ is a Wilson prime if and only if
\[ \pi\ \text{ divides }\ \Theta(\pi):=\Dd\pi+\bigl(f'+\kappa(\pi)\bigr)D\pi . \]
\end{theorem}
\begin{theorem}\label{thm:B}
In cases \textup{(I), (II)} write $f'=x^2+\varphi$ $(\varphi=1$, resp.\ $0)$, and let $a\in\F_q$ be the square root of
$\varphi+\kappa(\pi)$, $t=x+a$. Then $\pi$ is a Wilson prime if and only if
\[ \Dd\pi=t\,D(t\pi). \]
There is no Wilson prime of degree $d\equiv0$ or $3\pmod4$.
\end{theorem}
\begin{theorem}\label{thm:C}
In case \textup{(III)} let $d\ge4$ and $\kappa=\kappa(\pi)$. Then $\pi$ is a Wilson prime if and only if
\[ \Dd\pi+(x^4+x^2+\kappa)\,D\pi=(x^2+x+1+\kappa)\,\pi . \]
There is no Wilson prime of degree $d\equiv2$ or $3\pmod 4$, $d\ge4$.
\end{theorem}
In case (III) the two primes of degree $2$, $x$ and $x+1$, are Wilson primes, and the identity of
Theorem~\ref{thm:C} does not hold for them.

\section{Reduction to a linear coefficient}
Fix a prime $\pi$ of degree $d$, $\mathbf{F}_\pi=A/\pi$ its residue field, $\rho\colon V_d\to\mathbf{F}_\pi$ the bijection of
Lemma~\ref{lem:res}, and define the $k$-linear map $\partial\colon\mathbf{F}_\pi\to\mathbf{F}_\pi$ by
$\partial(\rho(v))=D(v)\bmod\pi$. Every $k$-linear endomorphism of $\mathbf{F}_\pi$ is uniquely
$z\mapsto\sum_{j=0}^{d-1}\lambda_jz^{q^j}$; let $\lambda_0$ be the coefficient of $z$ for $\partial$.
\begin{proposition}\label{prop:lin}
$W_d\equiv-1+\pi\lambda_0/D\pi\pmod{\pi^2}$. So $\pi$ is a Wilson prime if and only if $\lambda_0=0$.
\end{proposition}
\begin{proof}
The completion of $A$ at $\pi$ is $\mathbf{F}_\pi[[\pi]]$. For $a\in A$ write $a\equiv\bar a+\delta(a)\pi\pmod{\pi^2}$,
$\bar a,\delta(a)\in\mathbf{F}_\pi$. Then $\delta$ is a $k$-derivation with $\delta(\pi)=1$, so
$\delta=\overline{D(\cdot)}/\overline{D\pi}$ because $\Omega_{A/k}=A\,dx$. The polynomial
$e(z)=\prod_{v\in V_d}(z-v)$ is $k$-linear, monic of degree $q^d$, with coefficient of $z$ equal to
$\prod_{v\neq0}(-v)=W_d$. Modulo $\pi$ it is $z^{q^d}-z$, so $e(z)\equiv z^{q^d}-z+\pi g(z)\pmod{\pi^2}$ with $g$
a $k$-linear polynomial over $\mathbf{F}_\pi$ of degree $<q^d$. For $v\in V_d$, $v^{q^d}\equiv\bar v\pmod{\pi^2}$, so
$0=e(v)\equiv\bar v-v+\pi g(\bar v)$, i.e.\ $g(\bar v)=\delta(v)$. Hence $g=\partial/\overline{D\pi}$ as functions
on $\mathbf{F}_\pi$, hence as polynomials. Compare the coefficients of $z$.
\end{proof}
\begin{lemma}\label{lem:trace}
$\tr_k(M_a\circ\partial)=\Tr_{\mathbf{F}_\pi/k}(a\lambda_0)$ for $a\in\mathbf{F}_\pi$, where $M_a$ is multiplication by $a$.
So $\lambda_0=0$ if and only if $\tr_k(M_a\circ\partial)=0$ for all $a$.
\end{lemma}
\begin{proof}
Let $\phi$ be the $q$-Frobenius. For $0<j<d$ the trace $\tr_k(M_b\phi^j)$ is $k$-linear in $b$, hence equal to
$\Tr(c_jb)$ for some $c_j$; conjugation by $M_\zeta$ gives $\Tr(c_jb)=\Tr(c_jb\zeta^{q^j-1})$ for all $b$, so
$c_j(1-\zeta^{q^j-1})=0$, and $c_j=0$ on taking $\zeta$ a generator of $\mathbf{F}_\pi^\times$. Finally
$\tr_k(M_b)=\Tr_{\mathbf{F}_\pi/k}(b)$.
\end{proof}

\section{The pairing and the kernel}
For $b,c\in A$ put $\langle b,c\rangle=\Res_\infty(bc\,dx/\pi)$.
\begin{lemma}\label{lem:pair}
$\langle b,c\rangle=\Tr_{\mathbf{F}_\pi/k}\bigl(\bar b\bar c/\overline{D\pi}\bigr)$. It induces a non-degenerate symmetric
$k$-bilinear form on $\mathbf{F}_\pi$ with $\langle ab,c\rangle=\langle a,bc\rangle$.
\end{lemma}
\begin{proof}
$dx$ has neither zero nor pole at the affine points, so $bc\,dx/\pi$ has poles only at $\infty$ and at the zeros of
$\pi$, which are simple and form one Galois orbit; since $d\pi=D\pi\,dx$ the residue at a zero $Q$ is $(bc/D\pi)(Q)$.
Apply the residue theorem (signs are immaterial in characteristic $2$).
\end{proof}
In $A\otimes_kA$ write $a_1=a\otimes1$, $a_2=1\otimes a$, and let $G=y_1+y_2+1$.
\begin{lemma}\label{lem:R0}
There is a unique $R_0\in A\otimes_kA$ with $(x_1+x_2)R_0=(\pi_1+\pi_2)\,G$.
\end{lemma}
\begin{proof}
$A\otimes A$ is a domain, and $A\otimes A/(x_1+x_2)\cong A[Y]/\bigl((Y-y)(Y-y-1)\bigr)\cong A\times A$, the two factors
corresponding to $y_2=y_1$ and $y_2=y_1+1$. The image of $(\pi_1+\pi_2)G$ is zero in both: in the first
$\pi_1=\pi_2$, in the second $G=0$.
\end{proof}
\begin{lemma}\label{lem:repro}
Write $R_0=\sum_ir_i\otimes s_i$. Then $\sum_i\langle b,s_i\rangle r_i\equiv b\pmod\pi$ for every $b\in A$.
\end{lemma}
\begin{proof}
It suffices to evaluate at a zero $P$ of $\pi$ over $\bar k$, extending the pairing $\bar k$-linearly in the second
variable. As $\pi(P)=0$, the left side becomes $\Res_{Q=\infty}\,b(Q)\,C_P(Q)\,dx$ with
$C_P=(y+y(P)+1)/(x+x(P))$. The function $x+x(P)$ has simple zeros at $P$ and at the conjugate point $P'$, where
$y(P')=y(P)+1$; the numerator of $C_P$ vanishes at $P'$ and equals $1$ at $P$. So $b\,C_P\,dx$ has poles only at $P$
and $\infty$, with residue $b(P)$ at $P$. Apply the residue theorem.
\end{proof}
\begin{proposition}\label{prop:top}
Write $R_0=\sum_{j\in S}m_j\otimes r_j$, and assume $d\ge\gamma-1$. Then $r_j=0$ for $j>d+\gamma-2$, and:
\begin{itemize}
\item[] in genus $1$: $r_{d+1}=1$, $r_d=\pi_{d-1}$;
\item[] in genus $2$: $r_{d+3}=1$, $r_{d+2}=\pi_{d-1}$, $r_{d+1}=\pi_{d-2}+x$, $r_d=\pi_{d-3}+\pi_{d-1}x$.
\end{itemize}
Consequently
\[ R:=R_0+\pi\otimes\pi_{d-1}\ \ (g=1),\qquad
R:=R_0+x\pi\otimes\pi_{d-1}+\pi\otimes\bigl(\kappa(\pi)+\pi_{d-1}x\bigr)\ \ (g=2) \]
belongs to $V_d\otimes_kA$.
\end{proposition}
\begin{proof}
We have $x\,m_j=m_{j+2}$; $y\,m_j=m_{j+\gamma}$ for $j$ even, and $y\,m_j=m_{j+\gamma}$ plus a combination of $m_i$
with $i\le j+1$ for $j$ odd ($y\cdot x^iy=x^iy+x^if$). Recall $\pi_j=0$ for $j\notin S$. Hence the coefficient $N_n$ of $m_n$ (first variable) in
$(\pi_1+\pi_2)G=\pi_1y_1+\pi_1(y_2+1)+\pi_2(y_1+y_2+1)$ is $\pi_{n-\gamma}$ for every $n\ge d+2$, because the other
terms have degree at most $\max(d+1,\gamma)\le d+1$ in the first variable. Comparing coefficients of $m_n$ in
$(x_1+x_2)R_0$ gives $r_{n-2}+x\,r_n=N_n$ for all $n$. As $R_0$ has finite support, descending induction gives $r_j=0$ for $j>d+\gamma-2$,
then the listed values from $n=d+\gamma,\dots,d+2$. The elements $\pi$ and $x\pi$ have coefficients $1$ on $m_d$,
resp.\ $m_{d+2}$, and $x\pi$ has coefficient $\pi_{d-2}$ on $m_d$; so $R$ has no component on $m_j$ with $j-d\in S$.
\end{proof}
\begin{proposition}\label{prop:theta}
Let $R=\sum_{j}m_j\otimes t_j$, the sum over the monomials of $V_d$. Then $\langle m_i,t_j\rangle=\delta_{ij}$ and
\[ \sum_jD(m_j)\,t_j\equiv\Dd\pi+\bigl(f'+\kappa(\pi)\bigr)D\pi\pmod\pi . \]
\end{proposition}
\begin{proof}
$R-R_0\in\pi A\otimes A$, so Lemma~\ref{lem:repro} gives $\sum_j\langle m_i,t_j\rangle m_j\equiv m_i\pmod\pi$, and
$V_d\cap\pi A=0$ gives the duality. Let $\mu\colon A\otimes A\to A$ be the multiplication, and let $D_1$, $\Dd_1$ act
on the first factor. The left side is $\mu(D_1R)$. Since $D(\pi)c\equiv D\pi\cdot c$ and
$D(x\pi)c\equiv xD\pi\cdot c\pmod\pi$, Proposition~\ref{prop:top} gives
$\mu(D_1R)\equiv\mu(D_1R_0)+\kappa(\pi)D\pi$ in both genera (in genus $2$ the terms $\pi_{d-1}xD\pi$ cancel). Apply
$\Dd_1$ to $(x_1+x_2)R_0=(\pi_1+\pi_2)G$, using \eqref{rules}, $D_1(x_1+x_2)=1$, $D_1G=(f')_1$:
\[ (x_1+x_2)\Dd_1R_0+D_1R_0=(\Dd\pi)_1G+(D\pi)_1(f')_1+(\pi_1+\pi_2)\Dd_1G . \]
Applying $\mu$, and $\mu(G)=1$, gives $\mu(D_1R_0)=\Dd\pi+f'D\pi$.
\end{proof}
\begin{proof}[Proof of Theorem \ref{thm:A}]
By the duality, $\tr_k(T)=\sum_j\langle T\bar m_j,\bar t_j\rangle$ for every endomorphism $T$ of $\mathbf{F}_\pi$. With
$T=M_a\circ\partial$ and Lemma~\ref{lem:pair}, $\tr_k(M_a\circ\partial)=\langle a,\sum_jD(m_j)t_j\rangle
=\langle a,\Theta(\pi)\rangle$. By Proposition~\ref{prop:lin}, Lemma~\ref{lem:trace} and non-degeneracy, $\pi$ is a
Wilson prime iff $\Theta(\pi)\equiv0\pmod\pi$. The hypothesis $d\ge\gamma-1$ of Proposition~\ref{prop:top} is $d\ge2$
in genus $1$ and $d\ge4$ in genus $2$. In genus $2$ and $d=2$ the primes are $x$ and $x+1$, $\kappa=0$,
$\Theta(\pi)=f'=x^2(x+1)^2$, and both are Wilson primes by direct computation.
\end{proof}

\section{Proof of Theorem \ref{thm:B}}
Here $\gamma=3$, $f=x^3+\varphi x+f_0$. Put $h=f'+\kappa(\pi)=x^2+\varphi+\kappa$ and $L=\Dd+hD$, so that
$\Theta(\pi)=L\pi$. From the formulas for $D$, $\Dd$ on $x^i$ and $y$,
\begin{align*} L(x^i)&=i\,x^{i+1}+i(\varphi+\kappa)x^{i-1}+\tbinom i2x^{i-2},\\
L(x^iy)&=L(x^i)\,y+\kappa x^{i+2}+(i+1)x^{i+1}+\kappa\varphi x^i+i\varphi x^{i-1}. \end{align*}
So $L(m_j)=\beta_jm_{j+2}+(\text{terms of degree}\le j+1)$, with $\beta_j=1$ if $j\equiv1,2\pmod4$ and $\beta_j=0$
otherwise. Therefore $\deg L\pi\le d+2$, and if $\pi\mid L\pi$ then $L\pi=(bx+a)\pi$ with $a\in\F_q$ and $b=\beta_d$.
Note $Dh=0$, $\Dd h=1$.

\emph{Case $b=0$}, i.e.\ $d\equiv0,3\pmod4$. Apply $D$ to $\Dd\pi+hD\pi=a\pi$: by \eqref{rules},
$D\Dd\pi=aD\pi$. Apply $\Dd$: $D\pi+h\,D\Dd\pi=a\,\Dd\pi$, i.e.\ $D\pi+ahD\pi=a(a\pi+hD\pi)$, so $D\pi=a^2\pi$.
This contradicts the fact that $D\pi$ is a unit modulo $\pi$. So there is no Wilson prime of such a degree.

\emph{Case $b=1$.} Put $t=x+a$. Applying $D$ to $\Dd\pi+hD\pi=t\pi$ gives $D\Dd\pi=\pi+tD\pi$. Applying $\Dd$ gives
$D\pi+h\,D\Dd\pi=D\pi+t\,\Dd\pi$, i.e.\ $h(\pi+tD\pi)=t(t\pi+hD\pi)$, so $h=t^2$, that is $a^2=\varphi+\kappa$.
Hence $\pi\mid L\pi$ implies $\Dd\pi+t^2D\pi=t\pi$ with $t=x+\sqrt{\varphi+\kappa}$, and the converse is trivial. Finally
$t\,D(t\pi)=t\pi+t^2D\pi$. \qed

\section{Proof of Theorem \ref{thm:C}}
Here $f=x^5+x^3+1$, $f'=x^4+x^2$, $h=x^4+x^2+\kappa$, $L=\Dd+hD$, $Dh=0$, $\Dd h=1$. One finds
$L(x^i)=i\,x^{i+3}+\cdots$ and $L(x^iy)=i\,x^{i+3}y+\cdots$, the omitted terms having degree at most $j+4$, where $j$
is the degree of the monomial. So $\deg L\pi\le d+6$, and the coefficient of $m_{d+6}$ in $L\pi$ is $1$ exactly when
$d\equiv2,3\pmod4$. Assume $L\pi=Q\pi$; then $Q$ is a combination of $1,x,x^2,y,x^3$. Applying $D$, then $\Dd$, to
$\Dd\pi+hD\pi=Q\pi$ gives as above
\[ D\Dd\pi=DQ\cdot\pi+Q\,D\pi,\qquad (1+DQ)\,D\pi=\bigl(\Dd Q+Q^2+h\,DQ\bigr)\pi . \]
So $\pi$ divides $1+DQ$, which has the form $c_0+c_1x^2+c_2x^4=(c_0+c_1x+c_2x^2)^2$ with $c_i\in\F_2$. If it is not zero, its
prime divisors in $A$ are among $x$, $x+1$ (of degree $2$) and $x^2+x+1$ (the prime of degree $4$). Hence $DQ=1$ if
$d\ge5$. Thus $Q=x+q_2x^2+q_0$,
and then $\Dd Q+Q^2+h=0$ reads $q_2+q_0^2+x^2+q_2x^4+x^4+x^2+\kappa=0$, i.e.\ $q_2=1$, $q_0=1+\kappa$. In particular $Q$
has no term in $x^3$, which excludes $d\equiv2,3\pmod 4$. The converse is trivial. For $d=4$ the only prime is
$x^2+x+1$; it is a Wilson prime and satisfies the identity, by direct computation. \qed

\section{Numerical verification}\label{sec:num}
For every prime in the ranges below, $W_d$ modulo $\pi^2$ was computed from the definition in exact arithmetic and
the Wilson property compared with Theorem~\ref{thm:A}, and with Theorems \ref{thm:B}, \ref{thm:C} (in case (III)
for $d\ge4$): no discrepancy on the $15\,302$ primes of the table. The numbers of primes agree with the zeta functions.
\begin{center}
\small\begin{tabular}{l|ccccccccccccc}
$d$ & 2&3&4&5&6&7&8&9&10&11&12&13&14\\\hline
(I) primes & 2&4&5&8&8&16&25&52&98&192&345&640&\\
(I) Wilson & 1&0&0&4&0&0&0&0&7&0&0&20&\\\hline
(II) primes & 4&16&54&192&652&2304&8100&&&&&&\\
(II) Wilson & 1&0&0&0&15&0&0&&&&&&\\\hline
(III) primes & 2&0&1&8&10&16&35&64&98&192&357&640&1162\\
(III) Wilson & 2&0&1&0&0&0&0&4&0&0&1&16&0\\
\end{tabular}
\end{center}
In addition, for all primes of degree at most $9$ in case (I), $10$ in case (III) and $8$ in case (II), the element
$R$ of Proposition~\ref{prop:top} was constructed explicitly and the congruence of Proposition~\ref{prop:theta} was
checked. The ancillary script \texttt{verify\_wilson\_char2.py} reproduces the table up to degree
$13$ in cases (I), (III) and $7$ in case (II), that is $6\,040$ of these primes, and also computes $W_d$ as a plain
product in small degrees.

\section{Status and questions}
Theorems \ref{thm:A}, \ref{thm:B}, \ref{thm:C} are proved above. Nothing in this note has been checked by a third
party. Open: some degrees allowed by Theorems \ref{thm:B}, \ref{thm:C} carry no Wilson prime in the range of the table
($6$, $9$ in case (I), $5$ in case (II), $5$, $8$ in case (III)); in case (I) the Wilson primes of the table occur
exactly in the degrees $d\equiv2,5\pmod 8$. We do not know the exact set of degrees with Wilson primes, nor whether
there are infinitely many Wilson primes in any of the three rings.

\subsection*{Acknowledgement} This work was carried out with the AI system Claude (Anthropic), which performed the
computations and the drafting under the author's direction.

\end{document}